\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{173851}
\definecolor{blue}{HTML}{136B99}
\definecolor{rust}{HTML}{AA401C}
\definecolor{teal}{HTML}{087568}
\usepackage[colorlinks,allcolors=blue]{hyperref}
\hypersetup{pdftitle={How Many Menus Determine a Ranking Distribution?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}

\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\win}[2]{p(#1\mid #2)}
\setlist{itemsep=2pt,topsep=4pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.7ex \@plus -.8ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex \@plus .6ex \@minus -.2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\title{\vspace{-2.5em}How Many Menus Determine a Ranking Distribution?}
\author{Ryan Saklad}
\date{December 2026\vspace{-0.8em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
Each respondent chooses a favorite from one menu. Do the resulting choice shares determine the distribution of complete rankings? Suppose the $n$ alternatives are known points in the plane, respondents rank them by projection onto a random direction, and ties have probability zero. For $n\ge4$, the exact worst-case number of menus whose choice probabilities determine the entire ranking law is $\lceil n^2/2\rceil$. Pairs and triples attain the bound. Even adaptive selection of arbitrarily large menus cannot improve it. We also determine the cost for lists of pairs and triples fixed before the points are known. The key is to draw a graph whose edges are the observed winner probabilities. Connectivity decides identification, and shortest paths give sharp error bounds for individual predictions. The results allow arbitrary direction laws, including discrete laws, and parallel segments between alternatives.
\end{abstract}

\section{What can a survey of separate choices reveal?}\label{sec:intro}

If two products disappear, will customers who preferred the first to the second agree on a replacement? Market shares obtained from different customers on different menus need not answer this. We adapt Nunley's presentation \cite[\S1]{nunley} of Fishburn's four-product example \cite{fishburn}, also reproduced by Turansick \cite[Example~1]{turansick}. Each row describes a population split equally between two strict orders, best first.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
       &\text{half}&\text{half}\\ \hline
 \text{I} & a\,b\,c\,d & b\,a\,d\,c\\
 \text{II}& a\,b\,d\,c & b\,a\,c\,d
\end{array}
\]
Both $a$ and $b$ outrank $c$ and $d$, and each pair splits evenly. Every menu therefore has the same shares in both populations. Yet among customers preferring $a$ to $b$, the fraction preferring $c$ to $d$ is one in population I and zero in population II. The general failure was also stated by Barber\`a and Pattanaik \cite[p.~711]{barbera}. A different obstruction, based on the parity of a permutation, occurs in earlier work on shared sampling \cite{saklad,whichstep} and follows from the min-wise independence of even permutations for $n\ge4$ \cite[Theorem~4]{broder}. For related work on min-wise independent groups, see Franchi and Vsemirnov \cite{franchi}.

Suppose now that products have two known attributes. Each customer scores each product by a linear combination of the attributes using that customer's own weights. We allow any distribution of weights and let both signs occur. How many menus must the researcher present to recover the frequencies of \emph{all} rankings from separate choice shares? A large menu can give many numbers at once, so one might expect it to save a substantial number of questions.

\paragraph{Experiment.}
Let $I$ be a set of $n\ge2$ labeled alternatives with distinct locations $f_i\in\R^2$. A draw of $w\in\R^2$ ranks alternatives by decreasing $f_i\cdot w$. Assume the scores are almost surely distinct. For a nonempty $M\subseteq I$ and $i\in M$ the report is
\[
   \win{i}{M}=\Prob\{(f_i-f_j)\cdot w>0\text{ for all }j\in M\setminus\{i\}\}.
\]
One \emph{scalar report} gives this one probability. One \emph{whole menu} gives all of them for $i\in M$. Each observed probability is a population quantity. The cost is the number of questions. Estimating a choice share can require many respondents. Except where stated otherwise the design may depend on the locations. An adaptive design may choose its next question as a deterministic function of the earlier answers. The target is the distribution of the labeled order. Within any region of weights inducing one order, the relative frequencies of the individual weights are immaterial.

\begin{theorem}[Whole menus]\label{thm:whole}
For $n\ge4$ every planar configuration admits a fixed list of at most $\lceil n^2/2\rceil$ pairs and triples identifying the ranking law. If every point is a vertex of the convex hull and no two distinct segments joining alternatives are parallel, even an adaptive design using menus of unrestricted size needs at least this many in the worst case. For two and three alternatives the exact worst-case counts are one and four.
\end{theorem}

\noindent
The extremal configurations exist for every $n$. For example take $(2^i,4^i)$ for $0\le i<n$. The parabola is strictly convex and the slopes $2^i+2^j$ for $i<j$ are distinct. With $100$ alternatives, even a researcher allowed to ask for all $100$ shares at once can need $5{,}000$ menus.

\paragraph{Why size three?}
Normalize $w$ to lie on the unit circle. Each pair changes order at two antipodal directions. Write $m$ for the number of distinct unoriented tie lines. The $2m$ rays cut the circle into $2m$ sectors. Every nontrivial winner event is a single arc and, if nonempty, its two ends can be specified using only two opponents. Finding the probability of any one arc is easy once its endpoints are connected by observed arcs. The issue for whole menus is how many such connections one can buy together.

Section~\ref{sec:graph} gives the graph criterion and the exact scalar budget $2m-1$. Section~\ref{sec:whole} proves Theorem~\ref{thm:whole} by counting how far each menu travels around a convex polygon. Section~\ref{sec:uniform} treats lists that must be chosen before the coordinates arrive. Section~\ref{sec:accuracy} quantifies sensitivity to errors in the shares.

\paragraph{Earlier work.}
Block and Marschak \cite{blockmarschak}, Falmagne \cite{falmagne} and Fiorini \cite{fiorini} describe stochastic choice from arbitrary random rankings, while McFadden and Richter \cite{mcfaddenrichter} and Kitamura and Stoye \cite{kitamurastoye} characterize and test stochastic rationalizability on general menu collections. Turansick \cite{turansick} characterizes uniqueness in the unrestricted model. Chambers and Turansick \cite{chambers} study the size and structure of identifying preference domains. Turansick \cite[Theorem~6]{structured} describes the identified set when the analyst fixes a list of permitted preference types. Caradonna and Turansick \cite{caradonna} analyze observational equivalence under general restrictions on the available menus. In the setting here the permissible orders are known from the locations. This lets us turn the question of sufficiency of \emph{any} set of reports into a connectivity test.

Apesteguia, Ballester and Lu \cite[Proposition~1]{abl} recover a single-crossing random utility law from binary comparisons, Apesteguia and Ballester \cite{ab2023} extend ordered-type models to general menu domains, and Petri \cite{petri} characterizes rationalizability on the binary domain. On one half-turn the planar comparisons are single-crossing. A population spread around the entire circle can have every pair tied in frequency while all its mass moves to a different pair of opposite rankings. The third alternative links the two halves. The geometry uses the circular sequences of Goodman and Pollack \cite[\S2]{goodmanpollack}, allowing coincident events as in the more general treatment of allowable sequences \cite{feg}. The circular-interval viewpoint also occurs in two-crossing elections \cite[Lemma~1]{cw}.

The information available in one query matters. Kumar \cite{kumar} studies which individual preference types can be elicited. Dutta, Masatlioglu and Mu \cite{dutta} study observations of a person's sequence of choices along an expanding list. Chierichetti, Kumar and Tomkins \cite{ckt} study reconstruction of unrestricted random utility models with a choice oracle, and \cite{cgkpt} studies learning from small slates. The results of \cite[Theorems~1 and~10]{nunley} concern how many names must be observed together to predict a fixed sequence of possibly adaptive linked choices for arbitrary ranking laws. Here every menu is observed separately, every available ranking comes from the same attribute geometry, and we ask for the full law. Once that law is known, summing its masses gives the probability of any prescribed transcript of choices by one respondent.

\section{One edge for each observed probability}\label{sec:graph}

Write $N=2m$. List the tie rays $r_0,\ldots,r_{N-1}$ counterclockwise and index each sector by the ray immediately before it. Indices on the circle are taken modulo $N$. Neither a tie ray nor the origin has positive probability under the strictness assumption. We can therefore ignore endpoint conventions on the circle. For two distinct indices $u,v$ write $[u,v)$ for the sectors met by going counterclockwise from $r_u$ up to $r_v$. Put $[u,u)=\varnothing$.

\begin{lemma}[Sector representation]\label{lem:sectors}
The $N$ sectors give distinct orders. Every probability vector on them is the law of some population of strict rankings in the model. For any menu with at least two alternatives, a winner event is empty or is an arc $[u,v)$. In the latter case some submenu of size two or three gives that same winner event.
\end{lemma}

\begin{proof}
In each sector all comparison signs are constant. Any given strict order is an intersection of open half-planes through the origin. Within one of the corresponding open semicircles, the others cut out intervals. Their intersection is connected, so the order cannot recur in a second sector. Assigning the desired mass to one direction inside each sector realizes any prescribed vector.

For a fixed winner $i$, intersect the open semicircles on which $i$ beats each opponent. If some direction lies in all of them, cut the circle at its antipode, which is outside their closures. We have a finite family of ordinary intervals containing the chosen direction. The latest left endpoint and the earliest right endpoint define the intersection. Retain the opponents giving those endpoints.
\end{proof}

For a list of scalar reports, form the \emph{report graph} $G$. Its vertices are the $N$ tie rays. A proper nonempty arc $[u,v)$ contributes the undirected edge $uv$. Constant reports can be dropped. The data retain the orientation of each arc for reconstruction. Repeated edges add no information because the two arcs between given endpoints are complements.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(-3.20,0)}]
\foreach \k in {0,...,5}{
  \fill[blue!4] (0,0)--(\k*60:1.62) arc[start angle=\k*60,end angle=\k*60+60,radius=1.62]--cycle;
  \draw[ink!55] (0,0)--(\k*60:1.62);
}
\draw[ink!75] (0,0) circle (1.62);
\foreach \k/\ord in {0/abc,1/bac,2/bca,3/cba,4/cab,5/acb}{
  \node at (\k*60+30:1.02) {$\ord$};
  \node[ink] at (\k*60:1.93) {$r_{\k}$};
}
\draw[teal,line width=2pt] (300:1.62) arc[start angle=300,end angle=420,radius=1.62];
\draw[rust,line width=2pt] (60:1.62) arc[start angle=60,end angle=180,radius=1.62];
\node[ink] at (0,-2.28) {Ranking sectors};
\end{scope}
\begin{scope}[shift={(3.2,0)}]
\draw[ink!20] (0,0) circle (1.62);
\foreach \k in {0,1,2}{
  \draw[blue,line width=1.1pt] (\k*60:1.62)--(\k*60+180:1.62);
}
\draw[rust,line width=2pt] (60:1.62)--(180:1.62);
\draw[teal,line width=2pt] (300:1.62)--(60:1.62);
\foreach \k in {0,...,5}{
  \fill[ink] (\k*60:1.62) circle (2.4pt);
  \node[ink] at (\k*60:1.93) {$r_{\k}$};
}
\node[ink] at (0,-2.28) {Five observed probabilities};
\end{scope}
\end{tikzpicture}
\caption{Alternatives $a,b,c$ at angles $0^\circ,120^\circ,240^\circ$ on the unit circle. One share per pair gives the three diameters. The triple shares of $a$ (green) and $b$ (red) join the components into a tree. Crossing lines in the interior carry no vertex. For example, the mass of $abc$ is the share of $b$ against $c$ minus its share against both $a,c$.}
\label{fig:graph}
\end{figure}

\begin{theorem}[Identification from arbitrary reports]\label{thm:connected}
A list identifies the ranking law for all populations exactly when $G$ is connected. More generally, if $G$ has $c$ components, the set of laws giving the same reports as a strictly positive sector vector has affine dimension $c-1$. For disconnected $G$ there even exist two laws with disjoint supports and identical reports.
\end{theorem}

\begin{proof}
Let $x$ and $y$ be sector vectors, and introduce the cumulative differences
\[
 U_0=0,\qquad U_v=\sum_{j=0}^{v-1}(x_j-y_j),\qquad U_N=U_0.
\]
The difference of the probabilities of any arc $[u,v)$ is $U_v-U_u$, including arcs crossing the origin of the list. Conversely any vector $U$ with $U_0=0$ gives a zero-sum vector by $z_j=U_{j+1}-U_j$, and this correspondence is one-to-one. This cumulative change of variables is the incidence-matrix construction for circular-ones systems \cite{bor}, as used in \cite[\S3, Eq.~(6)]{eosv}.

The reports agree exactly when $U$ is constant on each component. The component containing $0$ has value zero. The other $c-1$ constants can be varied independently by small amounts about a strictly positive law. This proves the dimension formula. For $c>1$, take any nonconstant such $U$. The positive and negative parts of $z$ have equal nonzero mass. Normalize each by that mass to obtain the two disjoint laws.
\end{proof}

Reconstruction requires only a spanning tree. With $X_v=\sum_{j<v}x_j$ and $X_0=0$, the report for $[u,v)$ is $X_v-X_u+\mathbf1_{\{v<u\}}$. Hence we can determine all $X_v$ along a tree, then take first differences, setting $X_N=1$. A design determines an arc probability for every admissible population exactly when the endpoints are in the same component, by the same variation of component constants. A particular table can determine more. For example, if $a$ never beats $b$, then $a$ never wins any menu containing both. See Corollary~\ref{cor:intervals} for bounds from a given table.

\begin{corollary}[Exact scalar cost]\label{cor:scalar}
The minimum number of scalar reports needed in the worst case is $2m-1$. A fixed design attains it with one binary report per tie line and $m-1$ ternary winner reports. Every triple may contain the same prescribed alternative. The lower bound allows adaptive selection and menus of arbitrary size.
\end{corollary}

\begin{proof}
A connected graph on $2m$ vertices needs at least $2m-1$ edges. For adaptivity, run the design on the uniform sector law. If its final graph is disconnected, Theorem~\ref{thm:connected} gives a second law with all the same answers on this path. Induction through the decisions shows it follows the same path.

For the upper bound, first join the two rays on each line by a binary report and contract these edges. Write $L_{ij}$ for the tie line of $i,j$. A noncollinear triple $i,j,k$ has three winning arcs, and $i$'s share connects $L_{ij}$ and $L_{ik}$. This follows by intersecting two nonparallel open semicircles, each of which supplies one boundary. With collinear points all three lines are already the same.

Fix an anchor $a$. The ternary reports from menus containing $a$ connect every two distinct lines $L_{ai},L_{aj}$, and every other line $L_{ij}$ to $L_{ai}$. Thus the contracted graph is connected. Choose the $m-1$ reports of a spanning tree. This also proves the claim for $m=1$.
\end{proof}

\paragraph{The value of a third alternative.}
If $m>1$, two different pairs of opposite sectors support disjoint ranking laws giving every binary comparison probability $1/2$, by putting half the mass in each sector of the chosen pair. Thus observing more respondents on pairs alone cannot suffice. If all candidate populations use directions in the same specified open semicircle, each nonconstant comparison switches once there. Consecutive differences of binary margins then recover the ranking masses \cite[Proposition~1]{abl}.

\section{How much can a whole menu save?}\label{sec:whole}

For a menu whose points are in convex position, move the direction of projection once around the circle. Each vertex in turn is the unique maximizer between the outward normals to its two incident edges. At each such normal the two endpoints of the edge tie for first place. The winner reports therefore form a cycle on the outward normals of the menu polygon. A binary menu joins the two opposite normals of its segment. For connectivity we may replace any of these cycles by a clique on the same vertices.

This observation leads to a geometric covering problem. Pinchasi and Yerushalmi \cite{pinchasi} study the number of convex polygons needed to cover the \emph{undirected} segments of a point set. For our problem the two orientations of a segment may be needed separately. Furthermore the chosen menus must join all the observed rays into one component.

\subsection{The lower bound on a convex polygon}

Take $n\ge3$ points in strictly convex position with no parallel segments and number them counterclockwise in $\mathbb Z/n\mathbb Z$. Let $e_{i,d}$ be the clockwise quarter-turn of the vector from $i$ to $i+d$, viewed as a ray, for $1\le d<n$. All $n(n-1)$ of these rays are different. Assign $e_{i,d}$ the weight $g(e_{i,d})=d$, the forward gap of the segment.

\begin{lemma}[Cost of connectivity]\label{lem:gaps}
Suppose each of $L$ sets of rays has total weight at most $n$, and joining the vertices of each set by a clique makes the whole graph connected. Then
\[
                  (n-1)L\ \ge\ \frac{n^2(n-1)}2-1.
\]
\end{lemma}

\begin{proof}
Write $N=n(n-1)$ and discard empty sets. If the set sizes are $t_1,\dots,t_L$, the $j$th clique can reduce the component count by at most $t_j-1$. Consequently $\sum_j t_j\ge N+L-1$, the usual connected hypergraph inequality \cite[Observation~2.4]{martinsson}. Every ray must occur. Its first occurrence costs its weight, and each repetition costs at least one. Therefore
\[
 nL\ \ge\ n\sum_{d=1}^{n-1} d+\left(\sum_j t_j-N\right)
       \ \ge\ \frac{n^2(n-1)}2+L-1.\qedhere
\]
\end{proof}

Each nonsingleton menu satisfies the weight condition with equality. Its counterclockwise edges advance exactly once around the original polygon. This holds for a pair too, whose two gaps sum to $n$. Connectivity is necessary along the query path for a uniform sector law by Theorem~\ref{thm:connected}. Thus even adaptive designs require at least $\lceil n^2/2-1/(n-1)\rceil$ menus, equal to $\lceil n^2/2\rceil$ for $n\ge4$ and four for $n=3$.

\subsection{An attaining design}

\begin{lemma}[Pairs and triangles]\label{lem:construction}
For the same convex configurations with $n\ge4$, a fixed design of $\lceil n^2/2\rceil$ pairs and triples suffices.
\end{lemma}

\begin{proof}
First take the $n$ adjacent pairs $\{i,i+1\}$ and the $n$ triples $\{i,i+1,i+2\}$. The pairs join the rays of gap one to their opposites of gap $n-1$. Each triple connects two consecutive gap-one rays and also reaches one ray of gap $n-2$. Hence all rays with those three gaps belong to one component.

Pair off the remaining gaps $2,\ldots,n-3$ by the involution $d\mapsto n-1-d$. For a pair of different gaps $d,d'$ take
\[
                 \{i,\ i+d,\ i-1\} \qquad (i\in\mathbb Z/n\mathbb Z).
\]
The three gaps in order are $d,d',1$. As $i$ varies, every ray of each of the two new gaps is joined to the component already constructed.

For odd $n=2h+1$ one gap, $d=h$, is its own partner. Use the same triples with $i=0,1,\ldots,h$. Their two gap-$h$ rays start at $i$ and $i+h$. These starts cover all $n$ positions. The total number of menus is
\[
 \begin{cases}
 2n+n(n-4)/2=n^2/2,& n\ \text{even},\\
 2n+n(n-5)/2+(n+1)/2=(n^2+1)/2,& n\ \text{odd}.
 \end{cases}
\]
Theorem~\ref{thm:connected} now applies.
\end{proof}

\noindent
For example, a convex pentagon with no parallel chords needs thirteen menus. The five sides and five consecutive triples leave only the five rays of gap two. The three remaining menus can be $\{0,2,4\},\{1,3,0\},\{2,4,1\}$.

\subsection{Arbitrary locations}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:whole}]
First suppose there are no three collinear points and no parallel segments. Begin with the $h$ vertices of the convex hull. If $h=3$, take all three pairs and the triple. Otherwise use Lemma~\ref{lem:construction}.

Insert the interior points one by one. If there are $k$ previous points, order them around the new point $x$ as $v_0,\ldots,v_{k-1}$. Every successive angular gap is less than $\pi$, since otherwise the previous points would lie in a closed half-plane through the interior point $x$. Ask the $k$ triples
\[
                         \{x,v_j,v_{j+1}\},\qquad j\pmod k .
\]
Each triangle has counterclockwise boundary $x\to v_j\to v_{j+1}\to x$. Its cycle joins the rays of the two new directed segments to that of an old directed segment. Every new directed segment occurs this way. The graph remains connected. The number of menus is at most
\[
  \ceil{h^2/2}+\sum_{k=h}^{n-1}k
  =\binom n2+\ceil{h/2}
  \le \ceil{n^2/2}.
\]
For $h=3$ the initial cost is actually four, one less than $\lceil h^2/2\rceil$.

Now allow parallel segments and collinearities. Choose one strict direction for each order realized by the given locations. There are finitely many strict inequalities at these chosen directions. A sufficiently small perturbation preserves all of them. Specifically, add $\delta(2^i,4^i)$ to point $i$, numbering from zero. For each two different unordered pairs the determinant of their chord vectors is quadratic in $\delta$ with nonzero leading coefficient by the parabola example. Hence every sufficiently small positive $\delta$ avoids parallel segments and collinear triples. The perturbed geometry admits every original order. Its identifying list therefore works on the original set of orders as well, since each answer depends only on the order. For $n=3$ three binary menus and the triple always suffice by Corollary~\ref{cor:scalar}. For $n=2$ the single binary menu is necessary and sufficient.
\end{proof}

\section{A list fixed before the locations are revealed}\label{sec:uniform}

Suppose a survey designer must choose all pairs and triples in advance. The analyst will know the locations when interpreting the results. We require the same list to identify for every fixed configuration. Theorem~\ref{thm:whole} allowed the design to depend on that configuration.

\begin{theorem}[Universal lists of small menus]\label{thm:universal}
For $n\ge3$, put $B=\binom n2$. A fixed list of pairs and triples works for every configuration if and only if it contains all $B$ pairs and its triples form a connected covering of the pairs. The least list size is
\[
                    B+\ceil{(B-1)/2}.
\]
Here a connected covering means that every pair belongs to some triple and the triples are connected by steps that share a pair.
\end{theorem}

\begin{proof}
Any given pair can be made a side of a convex configuration without parallel segments. Every third point is then on the same side of that segment. Only the binary menu supplies the inward normal to the segment as a report endpoint. Omission would leave an isolated vertex, so every pair is required.

For a configuration without collinear triples or parallel segments, contract the binary edges. There is now one vertex per unordered pair. A triple connects its three pairs. Connectivity of the resulting graph is exactly the connected covering condition. This proves necessity. For sufficiency in any configuration, identify pairs giving the same tie line. A collinear triple becomes a single vertex, and every other triple still connects its three lines. These identifications preserve connectivity.

The minimum number of triples is the connected covering number studied by Forge and Ram\'irez Alfons\'in \cite{forge}. The exact value $\lceil(B-1)/2\rceil$ is due to Chappelon, Knauer, Montejano and Ram\'irez Alfons\'in \cite[Theorem~3.2]{chappelon}. For completeness, the lower bound counts at most two component mergers per triple. The following construction also gives the upper bound.

Number the alternatives $1,\ldots,n$, starting with the pair $\{1,2\}$. For each new $k=3,\ldots,n$, pair up the earlier alternatives and attach $k$ to each matched pair by a triple. When $k$ is odd, put $1,2$ together. When $k$ is even, leave $1$ unmatched. Thus each matched pair already belongs to the growing component. The only omitted pairs are $\{1,k\}$ for even $k\ge4$. Pair up those even indices and use $\{1,k,\ell\}$ on each matched pair $k,\ell$, whose edge is already present. If one $k$ is left, add $\{1,2,k\}$. Every triple has joined two new pair vertices to the initial component except possibly the last, which joins one.
\end{proof}

For $n=100$ the universal list costs $7{,}425$ menus. A list tailored to the locations costs at most $5{,}000$. This comparison concerns only the design stage. Both conclusions assume that the geometry is available at the interpretation stage.

\section{What happens when the shares are imprecise?}\label{sec:accuracy}

The previous results concern exact probabilities. The same graph measures the loss of accuracy from chaining reports. All bounds below compare two admissible populations. If both are within $\delta$ of each reported estimate, one may take $\eps=2\delta$.

\begin{theorem}[Sharp error for one prediction]\label{thm:distance}
Suppose $G$ is connected. Write $d_G$ for unweighted graph distance. If the selected probabilities for two populations differ by at most $\eps$ each, then for any arc $[u,v)$,
\[
  \left|\sum_{j\in[u,v)}(x_j-y_j)\right|\le d_G(u,v)\eps.
\]
For each target arc and every sufficiently small $\eps>0$ the bound is attained by strictly positive populations, one of which can be any fixed strictly positive sector vector.
\end{theorem}

\begin{proof}
In the notation of Theorem~\ref{thm:connected}, $U$ changes by at most $\eps$ along each graph edge. Sum along a shortest path. For equality take $U_i=\eps(d_G(u,i)-d_G(u,0))$. The triangle inequality gives the required edge bounds, while $U_v-U_u=\eps d_G(u,v)$. For any fixed interior $y$, $x_i=y_i+U_{i+1}-U_i$ is strictly positive for sufficiently small $\eps$ and sums to one.
\end{proof}

\begin{proposition}[Error for the whole ranking law]\label{prop:tv}
For a connected design let
\[
 C(G)=\frac12\max\left\{\sum_{i=0}^{N-1}|U_{i+1}-U_i|:
 U_0=U_N=0,\quad |U_u-U_v|\le1\ \text{for every }uv\in G\right\}.
\]
The largest possible total variation distance between two ranking laws whose observed shares differ by at most $\eps\ge0$ is exactly $\min\{1,C(G)\eps\}$. Moreover
\[
 m\ \le\ C(G)\ \le\ \frac12\sum_i d_G(i,i+1).
\]
Some design of minimum scalar size has $C(G)\le9m$. With all pairs and triples, $C(G)\le3m$. In this last graph any two rays have distance at most four, and two consecutive rays have distance at most three. Both distance bounds are sharp.
\end{proposition}

\begin{proof}
Connectedness makes the feasible set of potentials compact. The total variation of the difference induced by $U$ is half the displayed sum. For a maximizing $U$, rescale its cyclic differences by $\min(\eps,1/C(G))$. The positive and negative parts have common mass at most one, so padding them with the same nonnegative vector gives two probability vectors with the desired difference. This proves attainment. The potential alternating between zero and one proves the lower bound even when all possible arcs are observed. The upper bound follows from Theorem~\ref{thm:distance}.

In Corollary~\ref{cor:scalar}, choose a tree of depth at most two in the contracted graph, rooted at a fixed line $L_{ab}$. Each anchor line $L_{ai}$ is one step away, and every remaining line $L_{ij}$ attaches to one such line. Paths of length at most four in that tree lift to paths of length at most nine between arbitrary rays. They use at most one binary edge before, between and after the four ternary edges.

For the full design, let $\bar x$ be the opposite ray, and let $H_x=[x,\bar x)$. Denote by $r_{ij}$ the ray at which $j$ starts beating $i$. This notation allows different pairs to name the same ray. The binary edges join $x$ and $\bar x$. If $x=r_{ij}$ and $y=r_{kj}$, the two comparisons have a common winner. For distinct nonopposite starts their intersection has endpoints $x,\bar y$ or $y,\bar x$. Thus $d_G(x,y)\le2$, including the equal and opposite cases.

Now let $x=r_{ij}$, $y=r_{k\ell}$ and $j\ne\ell$. Write $s=r_{j\ell}$. Intersecting $H_x$ with $H_{\bar s}$ gives a report for $j$, and intersecting $H_y$ with $H_s$ gives one for $\ell$. In particular,
\[
\begin{array}{c|cc}
 &\text{inside }H_s&\text{outside }H_s\\ \hline
 x & d_G(x,\bar s)\le2 & d_G(x,s)\le1\\
 y & d_G(y,\bar s)\le1 & d_G(y,s)\le2 .
\end{array}
\]
For instance, if $x$ is strictly inside $H_s$ then the first intersection runs from $\bar s$ to $\bar x$, so one binary and one ternary edge suffice. If $x$ is strictly inside $H_{\bar s}$ it runs from $x$ to $s$. The second row follows in the same way. At $s,\bar s$ the binary edge suffices.

If both rays are in the same column, or $x$ is outside and $y$ inside, the table and the edge $s\bar s$ give distance at most three. In the remaining case $x\in H_s$, $y\notin H_s$. If $y$ immediately follows $x$, we must have $y=\bar s$. This proves the consecutive bound, hence the bound on $C(G)$. In general the ranking in the sector just after $y$ has $j$ above $\ell$ above $k$. Therefore $k\ne j$ and just after $\bar y$ the alternative $k$ beats $j$. Apply the table to $x,\bar y$ with $s$ replaced by $r_{jk}$. The second ray is now inside, giving a path of length at most three to $\bar y$ and four to $y$.

The diameter is four on \emph{every} strictly convex configuration with $n\ge4$ and distinct segment directions. Pick two disjoint hull sides. The inward normal to each side occurs only in its binary menu, hence is a leaf attached to the outward normal. The two outward normals cannot be adjacent as no triple contains both sides.

For sharpness of the consecutive bound, place labels $1,2,3,4$ at $(t,t^2)$ for $t=1,2,4,8$ in order. The rays $r_{21}$ and $r_{43}$ are leaves attached to $r_{12}$ and $r_{34}$, since all other points are to the right of the corresponding directed chords. The rays $r_{12}$ and $r_{34}$ cannot be adjacent as they involve four different labels and the six chord slopes are distinct. Thus $r_{21}$ and $r_{43}$ have distance four. Also $r_{34}$ and $r_{21}$ have distance three and are consecutive, as the largest chord slope is $12$ for the pair $3,4$ and the smallest is $3$ for $1,2$.
\end{proof}

\paragraph{Intervals and incomplete designs.}
One can also compute sharp probability bounds for a particular dataset, allowing missing reports and unequal precision. For every reported arc $[u,v)$ let $[\ell,h]$ be its allowed range. Introduce variables $X_i$ for the cumulative masses, up to a common additive constant. Put $b_{uv}=\mathbf1_{\{v<u\}}$. In a directed graph, use the two edges
\[
             u\longrightarrow v\ \text{of length }h-b_{uv},
 \qquad      v\longrightarrow u\ \text{of length }b_{uv}-\ell .
\]
For each $i$, include the edge $i+1\to i$ of length $b_{i,i+1}$, with indices reduced modulo $N$. This encodes nonnegativity of the sector mass $X_{i+1}-X_i+b_{i,i+1}$. Its sum over all $i$ is one. Check constant reports separately. The sole alternative in a singleton menu has share one and an empty winner event has share zero.

\begin{corollary}[Sharp bounds from one table]\label{cor:intervals}
The table admits a planar ranking law on the given locations exactly when every constant share lies in its reported interval and the directed graph has no negative cycle. If feasible, write $D$ for directed shortest-path length. The possible probabilities of $[u,v)$ form precisely
\[
          [\,b_{uv}-D(v,u),\ b_{uv}+D(u,v)\,].
\]
\end{corollary}

\begin{proof}
This is the classical difference-constraint argument \cite[Theorems~3.1 and 3.3 and Corollary~3.5]{paths}. An edge $a\to b$ of length $w$ imposes $X_b-X_a\le w$. Summing along paths gives both inequalities and rules out negative cycles. The sector edges alone give a directed cycle visiting all vertices. Hence without negative cycles the distances are finite. Set $X_i=D(u,i)$ for the upper endpoint or $X_i=D(v,i)$ for the lower endpoint. Each is feasible by the triangle inequality. Subtract $X_0$ from all entries to use the original cumulative coordinates. Convex mixtures fill in the interval.
\end{proof}

\paragraph{Scope of the geometry.}
An ambient space of larger dimension causes no difficulty if all feature differences lie in a subspace of dimension at most two. Orthogonal projection onto that subspace preserves every comparison. Three independent directions already allow the opening example with the \emph{same} features for both laws. Take scores
\[
                 2z+x,\quad 2z-x,\quad -2z+y,\quad -2z-y
\]
and $z=1$. In the first population $x=y$ is a fair sign. In the second $x=-y$ is a fair sign. The two resulting ranking laws are exactly those in Section~\ref{sec:intro}. The example also explains why including alternative-specific intercepts in a two-attribute model changes the question. It implements the third coordinate by a constant.

\section{Verification and scope}\label{sec:formal}

The Lean proofs pass from distinct points to a finite list of strict orders. Cutting the circle along a reference comparison line turns score differences on each open half-turn into signed affine functions of one variable. The proofs account for parallel chords, realize each sector and reduce every nonempty winner event to two active comparisons. Under almost surely strict scores, they transfer probability laws in both directions between measurable weights and finite sector vectors.

For scalar reports, the verification covers the endpoint test on laws of real weights, the disjoint witnesses and the kernel dimension. It includes the minimum anchored design, its diameter bound and the adaptive lower bound. For Theorem~\ref{thm:distance} it includes small-error attainment at a fixed full-support distribution. It also gives the exact variation bound for a connected arc graph, the bounds for pairs and triples and the dyadic example. The interval test includes redundant reverse edges for nonnegativity. Their lengths equal the sums along the corresponding paths of single-sector edges.

For whole menus, the proofs establish the weighted lower bound for adaptive transcripts in the directed polygon model and transfer it to actual winner shares under convexity and nonparallelism. They verify attainment on the polygon, the dyadic witness and the passage from generic to arbitrary configurations.

For lists fixed before the locations are known, the proofs cover the characterization in Theorem~\ref{thm:universal} and the exact list size. The proof of the connected covering number of Chappelon et al.\ \cite{chappelon} adds four labels at a time.

For the upper bound in Theorem~\ref{thm:whole}, a single fixed design suffices for every population with almost surely strict scores. The proof finds a cyclic convex labeling or a surrounding triangle by ordering points around a pivot. A useful alternative to sorting around $x$ then uses only signs of determinants. Start with a triangle surrounding $x$ and insert each remaining label into the cyclic list by splitting a positive turn. This is the insertion step from the proof of Camion's theorem on strongly connected tournaments \cite{camion,devos}. The three initial directions straddle any line through $x$ avoiding them. Equivalently, the rank-two Grassmann--Pl\"ucker relation \cite[Theorem~1.1, Eq.~(2)]{lazarus} expresses zero as a positively weighted sum of the signed areas of the three initial directions against the new one. There must be both signs and hence a place to insert the new label.

\paragraph{Research process.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon developed the mathematical arguments, wrote and checked the formal proofs, searched for related work and drafted the exposition under the author's direction. The formal statements specify which conclusions were checked by machine.

\end{document}